\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=30mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15465C}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The second moment of the Erdos-Hooley Delta-function},
 pdfauthor={Scott Leibrand},
 pdfsubject={A fixed-width asymptotic with a Lean proof}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Ex}{\mathbb E_x}

\newcommand{\ph}{\varphi_{n,x}}
\newcommand{\ip}{\mathrm i}
\newcommand{\dx}{\,\mathrm d}

\newcommand{\ee}{\mathrm e}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\cod}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\roles}{\normalsize\bfseries Research disclosure\\[3pt]
\small Mathematics, Lean proofs and manuscript generated by
\textbf{OpenAI Codex (GPT-6.3 Astra)}\\[2pt]
\small Research direction and responsibility --- \textbf{Scott Leibrand}}
\title{\vspace*{-1.63cm}\bfseries The second moment of the\\ Erd\H os--Hooley Delta-function}
\author{\roles}
\date{\small 2 January 2027 \quad Second attribution correction}
\begin{document}
\maketitle
\vspace{-3.2ex}
\begin{center}
\begin{minipage}{.91\linewidth}\small
Multiple OpenAI Codex sessions identified this question during a wider
investigation, developed the arguments, wrote the Lean formalization
and manuscript, and conducted the automated checks. Scott Leibrand
initiated and directed the project, set objectives and verification
standards, and coordinated publication. He did not develop the proofs.
There has been no human peer review.
\end{minipage}
\end{center}
\begin{abstract}
How many divisors of an integer can lie in a single interval of fixed
logarithmic length? Write $\Delta_w(n)$ for the maximum at length $w$.
Gounder and Schmidt (Theorems~1--2) and Yoon (Paper~II,
Proposition~4.5(a)) already give the second-moment asymptotic
and its constant at unit length. We give an independent Lean
proof of $\sum_{n\le x}\Delta_w(n)^2\sim c\,w^2 x\log x$ for every fixed
$w>0$ and an explicit lower bound for $c$. The main estimate
bounds a pair of divisor Fourier transforms together. It saves a power
of the distance between their absolute frequencies, enough to give an
integrable majorant even at the unweighted second moment. We recover the
constant from mixed moments of the logarithms of the prime divisors and
give a probabilistic interpretation in terms of random subset sums.
The formalization includes the formula for the constant.
\end{abstract}

\section{The result}
For $n\ge1$ and $w>0$, set
\[
  \Delta_w(n)=\max_{a\in\R}\#\{d\mid n:a<\log d\le a+w\}.
\]
All logarithms are natural and all divisors are positive. The usual
Erd\H os--Hooley function is $\Delta=\Delta_1$.

\begin{theorem}\label{thm:main}
There is a real constant $c$ such that, for every fixed real $w>0$,
\begin{equation}\label{eq:main}
   \lim_{x\to\infty}\frac{1}{x\log x}\sum_{n\le x}\Delta_w(n)^2
      =w^2 c .
\end{equation}
The same $c$ works for every width and satisfies
\begin{equation}\label{eq:center-lower}
   c\ \ge\ \frac{3}{\pi^2(3/2-\log 2)}\ >\ 0.37672738274 .
\end{equation}
\end{theorem}

The maximum is taken separately for each $n$. In particular, the
root mean square of $\Delta(n)$ is asymptotic to $\sqrt{c\log x}$.
The theorem concerns the second moment. The first moment, studied
by Hooley \cite{Hooley} and more recently in
\cite{KT,FKT,BTmean}, poses a different problem.

\paragraph{Prior work and correction.}
Gounder and Schmidt~\cite[Theorems~1--2]{GS} and
Yoon~\cite[Paper~II, Proposition~4.5(a)]{YoonII} both give the unit-width
asymptotic and the constant in Theorem~\ref{thm:PD}. We missed both
references initially and added Yoon on 29 December. We thank Robin
Gounder for pointing out the overlap.

In Gounder and Schmidt's Theorem~2, take $t=2$, $z=1$ and $a=1$.
Then $\theta=4$ and the strict inequality is $2<3$. Their retained
fraction $V$ has density $4v^3$, so the removed fraction $1-V$ has
our density $4(1-v)^3$. The arithmetic factor is $1/\pi^2$, as
in the calculation below. Their theorem also allows
$h=(\log x)^{-\delta}$ for fixed $0\le\delta<1/2$ by taking
$a=1+\delta$. Their statement requires $h\le1$. Our Lean theorem
treats every fixed positive width and does not address shrinking widths.

Take
$f=1$, $z=1$ and $q=2$ in Yoon's proposition. Then $\theta=4$, $d(q)=1>0$ and
$\theta-1-q=1$. Since
$(1-t)^4\sum_{j\ge0}(j+1)^2t^j=1-t^2$, his factor $C_h$ equals
$1/(\Gamma(4)\zeta(2))=1/\pi^2$. Sorting the pieces of the random
partition does not affect the fair subset-sum law. His proof also gives
any fixed $w>0$ by replacing the smooth bounds $K_\pm(x)$ for
$\one_{[-1,0)}$ by $K_\pm(x/w)$. Their Fourier transforms remain smooth
and compactly supported, and their integrals acquire a factor $w$.
The resulting second moment acquires a factor $w^2$. We make no priority
claim for this asymptotic.

For comparison, de la Bret\`eche and Tenenbaum
\cite[Theorem 1.4]{BTmom} obtain, on taking unit weight,
\[
   \sum_{n\le x}\Delta(n)^2
      \ll x\log x\,\log_2 x\,\sqrt{\log_3 x},
\]
where $\log_j$ denotes the $j$-fold iterated logarithm. Their
Theorem 1.3 gives the order of magnitude for a wide class of weighted
moments. At exponent two it requires a prime-weight parameter $z>1$,
whereas unit weight gives $z=1$. Theorem~\ref{thm:main} removes both
iterated logarithms in this case and gives a limit for each fixed $w$.

\paragraph{Why the square helps.}
Put $L=\log x$, write $\tau(n)$ for the number of divisors of $n$, and set
\[
   t(n)=\tau(n)^2,\qquad A(x)=\sum_{n\le x}t(n),\qquad
   \Ex F=\frac{1}{A(x)}\sum_{n\le x}t(n)F(n).
\]
By the classical divisor sum evaluated below, $A(x)\sim xL^3/\pi^2$.
The problem is therefore to determine the limiting second moment of
the largest local concentration relative to its natural scale,
\begin{equation}\label{eq:change}
  M_w(n,x)=\frac{L\Delta_w(n)}{\tau(n)},\qquad
  \frac{\sum_{n\le x}\Delta_w(n)^2}{xL}
     = \frac{A(x)}{xL^3}\,\Ex M_w^2 .
\end{equation}
For $x>1$ the uniform measure on the points $\log d/L$, $d\mid n$,
has Fourier transform
\[
   \ph(u)=\frac{1}{\tau(n)}
         \sum_{d\mid n} \exp(-2\pi\ip u\log d/L).
\]
At each prime, the weight $t$ cancels the two normalizing denominators
in $|\ph(u)\ph(v)|$. The loss in the arithmetic--geometric mean
inequality for the two remaining factors measures how far apart their
oscillations are. Keeping that loss makes the two-dimensional integral
converge.

Section~\ref{sec:order} proves the resulting estimate and gives a short
proof of the order of magnitude. Section~\ref{sec:band} reduces the
limit to bounded frequencies. Sections~\ref{sec:moments}
and~\ref{sec:profile} prove convergence there. Section~\ref{sec:lower}
uses the width dependence to bound the constant.
Section~\ref{sec:constant} interprets the constant.
Section~\ref{sec:formal} describes the formal results and how to check them.

\section{A bound for two frequencies}\label{sec:order}

We first work with integer $x\ge2$. For $r\ge1$ let $d_r$ count ordered
factorizations into $r$ positive factors. The elementary estimate
\begin{equation}\label{eq:dr}
   \sum_{n\le x}d_r(n)\sim \frac{xL^{r-1}}{(r-1)!}
\end{equation}
follows by induction. Indeed, partial summation gives
$\sum_{n\le x}d_r(n)/n\sim L^r/r!$, and replacing $\lfloor x/n\rfloor$
by $x/n$ in the sum for $d_{r+1}$ costs at most $\sum_{n\le x}d_r(n)$.
The identity
\[
   \sum_{a\ge0}(a+1)^2 z^a=\frac{1-z^2}{(1-z)^4}
\]
gives $t(n)=\sum_{k^2\mid n}\mu(k)d_4(n/k^2)$, where $\mu$ is the
M\"obius function. After division by $xL^3$ the $k$-th contribution to
$A(x)$ is $O(k^{-2})$, by \eqref{eq:dr}. Dominated convergence gives
\begin{equation}\label{eq:total}
   A(x)\sim \frac{x L^3}{6\zeta(2)}=\frac{x L^3}{\pi^2}.
\end{equation}

\begin{proposition}\label{prop:pair}
For every $B>0$, uniformly for $|u|,|v|\le BL$,
\begin{equation}\label{eq:pair}
   \Ex |\ph(u)\ph(v)|\ll_B K(u,v),\qquad
   K(u,v)=\frac{1}{(1+|u|)(1+|v|)(1+\big||u|-|v|\big|)^{1/8}} .
\end{equation}
In particular, $K$ is integrable on $\R^2$.
\end{proposition}

We record the two arithmetic estimates needed for the proof.
\begin{lemma}\label{lem:mean}
If $f$ is nonnegative and multiplicative with $f(p^a)\le(a+1)^2$ at
every prime power, then
\begin{equation}\label{eq:mean}
   \sum_{n\le x}f(n)\ll\frac{x}{L}
       \exp\left(\sum_{p\le x}\frac{f(p)}p\right)
\end{equation}
with an absolute implied constant.
\end{lemma}
\begin{proof}
Expanding the Euler product for $p\le x$ bounds
$\sum_{m\le x} f(m)/m$ by the exponential in \eqref{eq:mean} times
an absolute constant, since each higher-power tail is at most $36/p^2$.
Write $\log n=\sum_{p^a\parallel n}a\log p$, split off the full prime
power, and then drop the coprimality condition on the remaining factor.
This gives
\[
 \sum_{n\le x}f(n)\log n
 \le\sum_{m\le x} f(m)\sum_{a\ge1}a(a+1)^2
       \sum_{p^a\le x/m}\log p
 \ll x\sum_{m\le x}\frac{f(m)}m .
\]
Here $p^a\ge 2^{a-1}p$ and Chebyshev's estimate bounds
$\sum_{p\le y}\log p$ by $O(y)$. Finally $\log x\le \log n+x/n$.
\end{proof}

\begin{lemma}\label{lem:cos}
For $B>0$ and $|s|\le 2BL$,
\begin{equation}\label{eq:cos}
   C(s):=\sum_{p\le x}\frac{\cos(2\pi s\log p/L)}p
    =\log L-\log(1+|s|)+O_B(1).
\end{equation}
\end{lemma}
\begin{proof}
The function $(z-1)\zeta(z)$, extended by $1$ at $z=1$, is continuous
and nonvanishing on each compact subset of $\Rea z\ge1$ by the classical
zero-free line theorem. Consequently, for $0<a\le4$ and $|b|\le4\pi B$,
\[
 \sum_p\frac{\ee^{-a\log p}\cos(b\log p)}p
  =\log|\zeta(1+a+\ip b)|+O(1)
  =-\log(a+|b|)+O_B(1).
\]
The first error is bounded by the absolutely summable prime-power terms
of the logarithmic Euler product. To cut off the sum at $p=x$ use
\[
  |\one_{[0,1]}(r)-\ee^{-r}|\le4(\ee^{-r}-\ee^{-2r})
   \qquad (r\ge0).
\]
With $r=\log p/L$, the sum of the right side against $1/p$ is $O(1)$
by the preceding formula at $b=0$ with $a=1/L$ and $2/L$. Taking
$b=2\pi s/L$ now proves \eqref{eq:cos}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
By conjugation take $u,v\ge0$. For fixed $x,u,v$ the function
$f(n)=t(n)|\ph(u)\ph(v)|$ is multiplicative, since divisor sums
factor over relatively prime arguments. It satisfies the hypothesis
of Lemma~\ref{lem:mean}. At $p$ put
$\alpha=2\pi u\log p/L$, $\beta=2\pi v\log p/L$,
$a=|1+\ee^{\ip\alpha}|$ and $b=|1+\ee^{\ip\beta}|$. Then
\begin{align}
 f(p)=ab
   &=2+\cos\alpha+\cos\beta-\tfrac12(a-b)^2 \notag\\
   &\le 2+\cos\alpha+\cos\beta
              -\tfrac18(\cos\alpha-\cos\beta)^2 .\label{eq:keep}
\end{align}
Indeed $2|\cos\alpha-\cos\beta|=|a-b|(a+b)\le4|a-b|$.
The last square, summed with weight $1/p$, is exactly
\begin{align*}
   C(0)+\tfrac12(C(2u)+C(2v))-C(u-v)-C(u+v)
   &=\log(1+|u-v|)\\
   &\quad+\log\frac{1+u+v}{\sqrt{(1+2u)(1+2v)}}+O_B(1).
\end{align*}
The second logarithm is nonnegative. Thus the prime sum in
\eqref{eq:mean} is at most $4\log L+\log K(u,v)+O_B(1)$.
Now \eqref{eq:mean} and \eqref{eq:total} prove \eqref{eq:pair}.

For integrability restrict by symmetry to $u\ge v\ge0$ and put $q=u-v$.
The integral with respect to $v$ of $((1+v)(1+v+q))^{-1}$ equals
$\log(1+q)/q$, extended by continuity at $0$. Multiplication by
$(1+q)^{-1/8}$ makes the remaining integral finite.
\end{proof}

Discarding the square in \eqref{eq:keep} leaves the nonintegrable
majorant $((1+|u|)(1+|v|))^{-1}$. The saving is allowed to vanish
on the diagonal. The gain away from it is enough for integrability.

\paragraph{The order of magnitude.}
For a fixed $B>0$ let $J_B(\xi)=(1-|\xi|/B)_+$ and let $k_B$ be its
inverse Fourier transform, $B(\sin(\pi Bt)/(\pi Bt))^2$ at $t$, with
the continuous value at zero. It is nonnegative, has integral one,
and $k_B(t)=B k_1(Bt)$. Put
\begin{equation}\label{eq:smooth}
 S_B(t)=\frac{L}{\tau(n)}\sum_{d\mid n} k_B(t-\log d)
   =\Rea\int_{-BL}^{BL}\ee^{2\pi\ip ut/L}
                 J_B(u/L)\ph(u)\dx u .
\end{equation}
Here and below we suppress $n,x$ on the left. Given $0<\delta<1$,
choose $B$ large enough that $\int_{-\delta}^\delta k_B(t)\dx t\ge1-\delta$.
For each interval $(a,a+w]$ every point of it contributes at least
this fraction of its mass to the integral over $(a-\delta,a+w+\delta]$.
Consequently
\begin{equation}\label{eq:sup}
 (1-\delta)M_w\le(w+2\delta)\sup_t S_B(t)
      \le(w+2\delta)\int_{-BL}^{BL}|\ph(u)|\dx u .
\end{equation}
Fix $\delta=1/2$. Squaring and applying Proposition~\ref{prop:pair}
yields $\Ex M_w^2\ll_w1$.

Conversely, integrate the number of divisors with $\log d\in(y-w,y]$
over $0\le y<L+w$. Each divisor contributes exactly $w$ on
$[\log d,\log d+w)$. Thus
\begin{equation}\label{eq:lower}
  w\tau(n)\le (L+w)\Delta_w(n),\qquad M_w\ge wL/(L+w).
\end{equation}
Together with \eqref{eq:change} and \eqref{eq:total} this proves
$\sum_{n\le x}\Delta_w(n)^2\asymp_w x\log x$ and gives $c\ge1/\pi^2$ once the limit exists.

\section{Passing from a bounded frequency range to a sharp window}\label{sec:band}

For $R>0$ put
\[
   V_R(y)=\Rea\int_{-R}^{R}\ee^{2\pi\ip uy}\ph(u)\dx u,\qquad
   H_R(n,x)=\max\left(0,\sup_{y\in\R} V_R(y)\right).
\]
We need only the following convergence statement at each fixed $R$.
\begin{proposition}\label{prop:band}
The limit $b(R)=\lim_{x\to\infty}\Ex H_R^2$ exists for every $R>0$.
\end{proposition}
We defer the proof to Section~\ref{sec:profile}. The point of the
reduction is that $R$ may be held fixed while taking the arithmetic
limit, even though the window in the normalized variable has length
$w/L$.

Write $\|F\|_{2,x}=(\Ex |F|^2)^{1/2}$. For $R'\ge R$,
\[
   |H_{R'}-H_R|\le\int_{R<|u|\le R'}|\ph(u)|\dx u.
\]
When $L\ge R'$ Proposition~\ref{prop:pair} with $B=1$ bounds the square
of the $L^2$ norm of the right side by a constant times
$\iint_{|u|,|v|>R} K(u,v)\dx u\dx v$. Taking $x\to\infty$ first,
we see that $\sqrt{b(R)}$ is Cauchy at infinity. Thus there is a finite
limit $b_\infty=\lim_{R\to\infty}b(R)$.

Fix $w>0$ and $0<\delta<1$. Choose $B$ as in \eqref{eq:sup} and keep
it fixed. For $R\le BL$ we have, simultaneously for $t\in\R$ and
$0\le h\le w$,
\begin{align*}
   |S_B(t+h)-V_R(t/L)|&\le E_{R,x}(n),\\
   E_{R,x}(n)&=\int_{R<|u|\le BL}|\ph(u)|\dx u
     +\frac{(B^{-1}+2\pi w)R^2}{L}.
\end{align*}
Indeed, in \eqref{eq:smooth} the difference of the two multipliers
on $[-R,R]$ is at most $(B^{-1}+2\pi w)|u|/L$ and $|\ph(u)|\le1$.
The same tail argument, now using Proposition~\ref{prop:pair} at $B$,
proves
\begin{equation}\label{eq:tail}
    \lim_{R\to\infty}\limsup_{x\to\infty}\|E_{R,x}\|_{2,x}=0 .
\end{equation}

For the upper estimate on $M_w$ use \eqref{eq:sup} with $h=0$.
For the reverse estimate note that
$\int_0^w S_B(t+h)\dx h\le M_w$ for every $t$. Indeed it is an
average against $k_B$ of translated window counts with the same
factor $L/\tau(n)$, by Fubini's theorem. Thus
\[
    w H_R\le M_w+wE_{R,x},
    \qquad
    M_w\le\frac{w+2\delta}{1-\delta}\,(H_R+E_{R,x}).
\]
Take $L^2$ norms and let $x$ tend to infinity, then let $R$ tend to
infinity. By \eqref{eq:tail},
\[
 w\sqrt{b_\infty}\le\liminf_{x\to\infty}\|M_w\|_{2,x}
 \le\limsup_{x\to\infty}\|M_w\|_{2,x}
 \le\frac{w+2\delta}{1-\delta}\sqrt{b_\infty}.
\]
Letting $\delta\downarrow0$ and using \eqref{eq:change} and
\eqref{eq:total} proves \eqref{eq:main} from
Proposition~\ref{prop:band} with
\begin{equation}\label{eq:coefficient}
   c=\pi^{-2}\lim_{R\to\infty}b(R).
\end{equation}
The bound $c\ge1/\pi^2$ follows from \eqref{eq:lower}. For real $x$
the numerator of \eqref{eq:main} is unchanged on replacing $x$ by
$\lfloor x\rfloor$, and the ratio of the two denominators tends to one.

\section{Moments of the prime divisors}\label{sec:moments}

With $x\ge2$ define, for each prime divisor of $n$ and $j\ge1$,
\[
 r_p=\frac{\log p}{L},\qquad
 P_j(n)=\sum_{p\mid n}(\log p)^j,\qquad
 S_j(n,x)=\sum_{p\mid n} r_p^j .
\]
Each prime occurs once, even if its square divides $n$. For $1\le n\le x$
we have $0\le S_j\le S_1\le1$. Let $J$ be a list of positive integers,
$s(J)$ the sum of its entries, and $U\subseteq J$ a selection of
\emph{positions}. Thus two equal entries can be selected separately.
Write $\mathrm B(a,b)=\int_0^1 y^{a-1}(1-y)^{b-1}\dx y$.

\begin{proposition}\label{prop:moments}
For every such list,
\[
  \lim_{x\to\infty}\Ex\prod_{j\in J}S_j(n,x)=c_J .
\]
The constants are determined by $c_\varnothing=1$ and
\begin{equation}\label{eq:rec}
  c_{(j,J)}=4\sum_{U\subseteq J}
      \mathrm B\big(j+s(U),4+s(J\setminus U)\big)\,c_{J\setminus U}.
\end{equation}
In particular $\Ex S_1\to1$.
\end{proposition}

Here is an elementary way to do the calculation. Write $D f(n)=f(n)\log n$,
let $*$ denote Dirichlet convolution, and let $\Lambda$ be the von Mangoldt
function. For an integer $d\ge1$ write $f\in\mathcal M(d,a)$ if
$\sum_{n\le x} f(n)=(a+o(1))xL^d$. The coefficient $a$ may vanish.

\begin{lemma}\label{lem:conv}
If $f\ge0$ and $f\in\mathcal M(d,a)$, then $Df\in\mathcal M(d+1,a)$ and
for every integer $k\ge0$,
\[
   (D^k\Lambda)*f\in\mathcal M\big(d+k+1,a\,\mathrm B(k+1,d+1)\big).
\]
\end{lemma}
\begin{proof}
For the assertion about $Df$, on $x/C<n\le x$ the logarithm differs
from $L$ by at most $\log C$. The part $n\le x/C$ has normalized
contribution at most $a/C+o(1)$ for each fixed $C>1$. Let $C$ grow.

For $k=0$ compare $f$ with $r=d_{d+1}$. By \eqref{eq:dr},
$r\in\mathcal M(d,b)$ with $b=1/d!$, and $Dr=(d+1)\Lambda*r$ by the
product rule and $D\one=\Lambda*\one$, where $\one(n)=1$. For every
$\epsilon>0$ there is $C_\epsilon$ such that for all $y\ge1$,
\[
 \abs{\sum_{n\le y}\big(f(n)-(a/b)r(n)\big)}
       \le\epsilon\sum_{n\le y}r(n)+C_\epsilon .
\]
Set $y=x/m$, multiply by $\Lambda(m)$ and sum over $m\le x$.
The error is at most $\epsilon\sum_{n\le x}(\Lambda*r)(n)+C_\epsilon xL$.
Division by $xL^{d+1}$ and then $\epsilon\downarrow0$ proves the
coefficient $a/(d+1)$ for $\Lambda*f$. Induction now uses
\[
 (D^{k+1}\Lambda)*f
    =D\big((D^k\Lambda)*f\big)-(D^k\Lambda)*(Df).
\]
Subtracting the two coefficients gives
$a(\mathrm B(k+1,d+1)-\mathrm B(k+1,d+2))=a\,\mathrm B(k+2,d+1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:moments}]
First observe that
\begin{equation}\label{eq:excess}
 G(n):=4(\Lambda*t)(n)-Dt(n)
   =t(n)\sum_{p^e\parallel n}\frac{e(e-1)}{3(e+1)}\log p\ge0 .
\end{equation}
This follows from
$4\sum_{i=1}^e(e-i+1)^2-e(e+1)^2=e(e-1)(e+1)/3$.
By \eqref{eq:total} and Lemma~\ref{lem:conv}, both terms on the
left have the same leading coefficient at degree four. Hence
$G\in\mathcal M(4,0)$. For $e\ge2$ the summand on the right, including
$t(n)$, is at least $t(n)e\log p/9$. This one nonnegative error will
account for all repeated prime factors.

Let $F_J(n)=t(n)\prod_{i\in J}P_i(n)$. We claim that, with $k=j-1$,
\begin{align}
 F_{(j,J)}(n)
    &=4\sum_{U\subseteq J}\big((D^{k+s(U)}\Lambda)*F_{J\setminus U}\big)(n)
      +E(n),\label{eq:expand}\\
 |E(n)|&\le19(\log n)^{k+s(J)}G(n).\notag
\end{align}
Indeed, the convolution terms belonging to a fixed $p^e\parallel n$
sum to
\[
 4\log p \sum_{\ell=1}^e (\log p^\ell)^k t(n/p^\ell)
    \prod_{i\in J}\big((\log p^\ell)^i+P_i(n/p^\ell)\big).
\]
For $e=1$ this equals the contribution from $p$ in the distinguished
factor $P_j(n)$ on the left, since $t(n)=4t(n/p)$. For $e\ge2$
each factor of the product is at most $(\log n)^i$ by the inequality
$\sum y_h^i\le(\sum y_h)^i$ for $y_h\ge0$. After removing the common
bound $(\log n)^{k+s(J)}$, the left contribution is at most
$t(n)\log p$. The right contribution is bounded by
$4\log p\sum_{\ell=1}^e t(n/p^\ell)$, which equals $t(n)e\log p$
plus the $p$-term of $G(n)$. Thus the two bounds together are at most
$19$ times that term, proving \eqref{eq:expand}.

Induct on the length of $J$, starting with $F_\varnothing=t$.
Lemma~\ref{lem:conv} applied to each convolution in \eqref{eq:expand}
and $G\in\mathcal M(4,0)$ give
\[
    F_J\in\mathcal M(3+s(J),c_J/\pi^2)
\]
with precisely \eqref{eq:rec}. Divide the summatory formula by
$A(x)L^{s(J)}$. Finally, $c_{(1)}=4\mathrm B(1,4)=1$.
\end{proof}

\section{Recovering the divisor profile from prime moments}\label{sec:profile}

The vector $S=(S_j)_{j\ge1}$ belongs to the compact product
$\mathcal K=[0,1]^{\{1,2,\ldots\}}$. By Proposition~\ref{prop:moments},
$\Ex G(S)$ has a limit for each polynomial in finitely many coordinates.
Such polynomials form a unital algebra separating points, so the
Stone--Weierstrass theorem gives the same conclusion for every
continuous $G:\mathcal K\to\R$.

The difficulty is to approximate a maximum taken over \emph{all}
real centers using these coordinates. We do this first for the whole
Fourier transform on the chosen frequency interval. Write
\[
    b_0(y)=\tfrac12(1+\ee^{-2\pi\ip y}),\qquad
    Q_{n,x}(u)=\prod_{p\mid n}b_0(ur_p).
\]
The prime factor of $\ph(u)$ for $p^e\parallel n$ is
$(e+1)^{-1}\sum_{\ell=0}^e\ee^{-2\pi\ip u\ell r_p}$.
For $e=1$ this equals $b_0(ur_p)$. For $e\ge2$, comparing both factors
to $1$ gives a difference at most $2\pi|u|(e+1)r_p$.
All factors have modulus at most $1$. Telescoping, using
$e+1\le3(e-1)$ for $e\ge2$, gives
\begin{equation}\label{eq:repeat}
  |\ph(u)-Q_{n,x}(u)|\le6\pi|u|\,(1-S_1),
\end{equation}
because $\sum_{p^e\parallel n}e r_p=\log n/L\le1$.

\begin{lemma}\label{lem:approx}
For $R>0$ and $\epsilon>0$ there is a continuous function
$F:\mathcal K\times[-R,R]\to\C$, depending on finitely many
coordinates, with the following property. For any finite or countable
sequence $r_i\ge0$ with $\sum_i r_i\le1$, set $s_j=\sum_i r_i^j$.
Then
\[
   \sup_{|u|\le R}\abs{\prod_i b_0(ur_i)-F(s,u)}\le\epsilon.
\]
\end{lemma}
\begin{proof}
The products converge uniformly on the band since
$|b_0(ur_i)-1|\le2\pi R r_i$. The factors may vanish, so introduce
a small bias $b_\eta=\eta+(1-\eta)b_0$, $0<\eta<1$. The product
changes by at most $2\pi R\eta$, independently of the number of
factors. Since $\Rea b_\eta(y)\ge\eta$, the principal logarithm is
continuous and $g(y)=\log b_\eta(y)/y$ extends continuously to $0$.
Choose a complex polynomial $P(y)=\sum_{j=0}^m a_j y^j$ approximating
$g$ within $\gamma$ on $[-R,R]$. Then
\[
  \abs{\sum_i \log b_\eta(ur_i)-
           \sum_{j=0}^m a_j u^{j+1}s_{j+1}}
    \le \gamma\sum_i|u|r_i\le R\gamma .
\]
Exponentiate the polynomial sum to obtain $F$. The biased product has
modulus at most one, so the error from this last approximation is at
most $\exp(R\gamma)-1$. Take $\eta$ and then $\gamma$ sufficiently small.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:band}]
For a continuous complex function $f$ on $[-R,R]$ set
\[
 \mathcal H_R(f)=\max\left(0,\sup_{y\in\R}
    \Rea\int_{-R}^R\ee^{2\pi\ip uy} f(u)\dx u\right).
\]
We have $\mathcal H_R(\ph)=H_R$ and
\[
     |\mathcal H_R(f)-\mathcal H_R(g)|\le2R\Norm{f-g}_\infty.
\]
The estimate is uniform in the center, even if the maximizing center
changes discontinuously. Thus $s\mapsto\mathcal H_R(F(s,\cdot))^2$
is continuous on $\mathcal K$. On actual profiles, for $\epsilon\le1$,
$|\ph|\le1$ and $|F(S,\cdot)|\le2$. By \eqref{eq:repeat} and
Lemma~\ref{lem:approx},
\[
   \abs{\Ex H_R^2-\Ex \mathcal H_R(F(S,\cdot))^2}
     \le 12 R^2\big(\epsilon+6\pi R\,\Ex(1-S_1)\big).
\]
The second expectation on the left converges. The expected deficit
on the right tends to zero by Proposition~\ref{prop:moments}.
Letting $\epsilon\downarrow0$ gives the required convergence and
proves \eqref{eq:main}.
\end{proof}

\section{A lower bound from two disjoint contributions}\label{sec:lower}

We now prove \eqref{eq:center-lower}. A single window near $\sqrt x$
already gives $c\ge 3/\pi^2$. For some integers this window is empty
because a large prime forces every divisor to be very small or very
large. On these integers we can move the window and recover
a contribution proportional to $c$ itself.

Write $x=\ee^{2t}$, fix $w>2$ and put $y=\ee^{t-w}$, $z=\ee^t$.
For $J=(y,z]$, set $D_J(n)=\#\{d\mid n:d\in J\}$.
Counting ordered pairs and using
$\gcd(d,e)=\sum_{a\mid d,\,a\mid e}\phi(a)$, with $\phi$ Euler's totient, gives
\[
 \sum_{n\le x}D_J(n)^2
  =\sum_{d,e\in J}\left\lfloor\frac{x\gcd(d,e)}{de}\right\rfloor
  \ge x\sum_{a\le y}\frac{\phi(a)}{a^2}
           \left(\sum_{y/a<m\le z/a}\frac1m\right)^2-x .
\]
The rounding costs at most $z^2=x$. For $a\le y$ the inner sum is
at least $w-2$ by integral comparison. Also
\[
 \log y-1\le\sum_{n\le y}\frac1n
  =\sum_{a\le y}\frac{\phi(a)}{a^2}\sum_{m\le y/a}\frac1{m^2}
  \le \zeta(2)\sum_{a\le y}\frac{\phi(a)}{a^2}.
\]
Thus this window contributes at least
$\{3(w-2)^2/\pi^2+o(1)\}x\log x$ as $t\to\infty$.

For $n=pm\le x$ with $p>\ee^{t+w}$ prime, $m<y$ and $p>z$.
Every divisor of $n$ either divides $m$ or is a multiple of $p$.
Hence $D_J(n)=0$, yet $\Delta_w(n)\ge\Delta_w(m)$, and $p$ is unique.
Fix $0<r<c$ and choose $v>0$ large enough that
$\sum_{m\le X}\Delta_w(m)^2\ge rw^2X\log X$ for $X\ge\ee^v$.
Put $a=t+w$ and $b=2t-v$. Once $b>a$, sum over
$a<\log p\le b$ with $X=x/p\ge\ee^v$. Since
$\log(x/p)/\log x\ge1-(\log p)/b$, the contribution is at least
\[
  rw^2 x\log x\sum_{a<\log p\le b}
         \frac{\log p}p\left(\frac1{\log p}-\frac1b\right).
\]
By Mertens' estimate $\sum_{\log p\le u}(\log p)/p=u+O(1)$,
the last sum equals
\[
 \int_a^b \frac{u-a+O(1)}{u^2}\dx u
    =\log(b/a)-1+a/b+O(1/a)\ \longrightarrow\ \log 2-\tfrac12 .
\]
Adding the disjoint contributions and taking $t\to\infty$ gives
$cw^2\ge 3(w-2)^2/\pi^2+rw^2(\log 2-1/2)$.
Now let $w\to\infty$ and then $r\uparrow c$.
This proves \eqref{eq:center-lower} and completes Theorem~\ref{thm:main}.
Here we used the same $c$ for all fixed widths. We took the limit in $x$
before varying $w$.

\section{A random subset-sum formula for the constant}\label{sec:constant}

We can specify $c$ without an arithmetic limit. Let $V_i$, $i\ge1$, be
independent with density $4(1-v)^3$ on $[0,1]$, and put
\[
    P_i=V_i\prod_{h<i}(1-V_h).
\]
This is the $\mathrm{GEM}(4)$ sequence. Its decreasing rearrangement has
the Poisson--Dirichlet distribution $\PD(4)$, in the convention of
\cite[\S 2.1]{AKM}. The nonnegative mass left after $m$ steps has
expectation $(4/5)^m$ and decreases to zero almost surely. Hence
$\sum_iP_i=1$ almost surely.

\begin{theorem}\label{thm:PD}
Given $P=(P_i)$, let $\nu_P$ be the law of $\sum_i\epsilon_i P_i$,
where the $\epsilon_i$ are independent fair bits, independent of $P$.
Almost surely $\nu_P$ has a continuous density $g_P$ supported on $[0,1]$.
Its maximum has finite second moment, and
\begin{equation}\label{eq:PD}
   c=\frac{1}{\pi^2}\E\!\left[\Norm{g_P}_\infty^2\right].
\end{equation}
\end{theorem}
The conditioning is essential. The maximum is computed for one sequence
of pieces before averaging over sequences. For a related use of
Poisson--Dirichlet approximation in the distribution of divisors,
Haddad~\cite{Haddad} studies the presence of at least one divisor in
a prescribed interval whose endpoint ratio tends to infinity. Here the
width stays fixed and the squared-divisor weight leads to parameter four.

\begin{proof}
For $j\ge1$ put $Z_j=\sum_i P_i^j$. We first show that
$\E\prod_{j\in J}Z_j=c_J$. Since $S_j\in[0,1]$, inserting $S_1$ into
a product changes its expectation by at most $\Ex(1-S_1)\to0$.
Hence $c_{(1,J)}=c_J$. Taking $j=1$ in \eqref{eq:rec} gives
\[
   c_J=4\sum_{U\subseteq J}
       \mathrm B\big(1+s(U),4+s(J\setminus U)\big)c_{J\setminus U}.
\]
The first piece of the random partition gives exactly the same equation
for the moments of $Z$, since
\[
   Z_j=V_1^j+(1-V_1)^j Z'_j ,
\]
where $Z'$ has the law of $Z$ and is independent of $V_1$. For
nonempty $J$ the term with $U=\varnothing$ has coefficient
$4/(4+s(J))<1$. All other terms involve shorter lists. This proves
uniqueness by induction, starting from the empty moment $1$.

It follows that $\Ex G(S)\to\E G(Z)$ for every continuous $G$ on
$\mathcal K$. The Fourier transform of $\nu_P$ is
$Q_P(u)=\prod_i b_0(uP_i)$, by independence and bounded convergence.
Use the same function $F$ of Lemma~\ref{lem:approx} on both sides
of the last convergence. Applied to $\mathcal H_R^2$ as in
Section~\ref{sec:profile}, this gives
\[
       b(R)=\E\big[\mathcal H_R(Q_P)^2\big].
\]
The argument also applies to $f\mapsto |f(u)f(v)|$ on a band containing
fixed $u,v$. Indeed this functional is Lipschitz on the ball of radius
two in the uniform norm. We deduce
\[
     \E |Q_P(u)Q_P(v)|=\lim_{x\to\infty}\Ex|\ph(u)\ph(v)|
        \ll K(u,v).
\]
The implied constant is absolute since we may take $B=1$ in
Proposition~\ref{prop:pair} once $L\ge\max(|u|,|v|)$.

By Tonelli's theorem,
$\E(\int_\R |Q_P(u)|\dx u)^2<\infty$. In particular $Q_P$ is
integrable almost surely. Fourier inversion for finite measures gives
the continuous density
\[
      g_P(y)=\int_\R \ee^{2\pi\ip uy}Q_P(u)\dx u .
\]
It is nonnegative and vanishes off $[0,1]$ by continuity and the
support of $\nu_P$. Truncation at $R$ converges uniformly in $y$,
with each truncated maximum bounded by $\int_\R|Q_P(u)|\dx u$.
The maxima are measurable since the suprema can be taken over
rational $y$. Dominated convergence in \eqref{eq:coefficient}
proves \eqref{eq:PD}.
\end{proof}

\clearpage
\section{Formal verification and scope}\label{sec:formal}

Theorems~\ref{thm:main} and~\ref{thm:PD} are formalized in Lean 4.35.0 using
the pinned mathlib revision in the accompanying sources. The statement
in \cod{Statement.lean} imports only mathlib. It takes a supremum over
all real centers of the cardinality of the positive divisors with
logarithms in $(a,a+w]$. This agrees with the maximum because the set of
attained counts is finite and nonempty. The cutoff is real, with the
sum taken from $1$ through its natural floor. The existential quantifier
for $c$ precedes the universal quantifier for $w$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Mathematical step & Lean declaration\\
\hline
Divisor-square asymptotic \eqref{eq:total} & \cod{DeltaLimit.total_limit}\\
Attainment of the divisor maximum & \cod{DeltaLimit.delta_attained}\\
Multiplicative estimate \eqref{eq:mean} & \cod{DeltaOrder.upper_mean}\\
Prime cosine estimate \eqref{eq:cos} & \cod{DeltaOrder.band_cosine}\\
Proposition~\ref{prop:pair} & \cod{DeltaOrder.normalizedPair}\\
Two-sided order at fixed width & \cod{DeltaOrder.quadraticOrder}\\
Proposition~\ref{prop:moments} & \cod{DeltaLimit.primeMoment_value}\\
Proposition~\ref{prop:band} & \cod{DeltaLimit.bandConvergence}\\
Passage to sharp windows & \cod{DeltaLimit.fromBands}\\
Formula \eqref{eq:coefficient} & \cod{Hooley.with_bands}\\
Lower bound \eqref{eq:center-lower} & \cod{CenterWindow.improved}\\
Decimal enclosure of the lower bound & \cod{CenterWindow.decimal_bound}\\
Theorem~\ref{thm:main} & \cod{Hooley.second_moment}\\
Random partition moments & \cod{StickFour.identify}\\
Two-frequency bound on the whole plane & \cod{DivisorProfile.global_pair}\\
Expected squared maximum & \cod{StickFour.identification}\\
Conditional subset-sum density & \cod{Hooley.subset_sums}\\
Theorem~\ref{thm:PD}, formula \eqref{eq:PD} & \cod{Hooley.distribution}\\
\hline
\end{tabular}
\end{center}

The formal proof uses the classical nonvanishing of $\zeta$ on
$\Rea z=1$ away from its pole, as proved in mathlib. It does not assume
the Riemann hypothesis. Several intermediate proofs differ slightly
from the presentation above. For example, the formal proof of
integrability in Proposition~\ref{prop:pair} bounds the kernel by a sum
of products of integrable one-variable functions after linear changes
of variables. The proof of the limit compares the two squared moments
directly. Neither proof requires a rate of convergence.

Run \cod{lake env python3 replay.py} with the specified toolchain and mathlib
available as described in the source archive. The script rebuilds the
local modules in a fresh directory, treats warnings as errors and
checks the reported dependencies of the audited declarations. The
only axioms reported for the main theorem are \cod{propext},
\cod{Classical.choice} and \cod{Quot.sound}. The proof of
Theorem~\ref{thm:main} does not depend on Theorem~\ref{thm:PD}.

The random model is implemented directly on a countable product of
unit intervals with the stated beta density. The fair choices use a
separate product of two-point probability spaces. The proof identifies
the subset-sum law with the measure given by the continuous density
for almost every partition. It also proves that the maximum is attained
in $[0,1]$. No result about convergence in law of ranked prime factors
or independent representation on a common probability space is needed.

\end{document}